\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=black,urlcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\author{Tuomas Peronvuo}
\date{2 January 2027}

\title{Four binary ones and their reversals\\[3pt]\large Four primality tests and delays in a fixed-base search}
\hypersetup{pdftitle={Four binary ones and their reversals}}
\begin{document}
\maketitle
\begin{abstract}
Let $N(a;c,d)=2^a+2^{a-d}+2^c+1$. Its reversal is $N(a;d,c)$. We give a range where a single negative Euler congruence proves primality in either orientation, even though the visible power of two in $N-1$ is smaller than the cube root of $N$. The range is $3\max(c,d)\le a\le7\min(c,d)/2$ with unequal positive gaps. An exact two-obstruction lemma explains the range. We then treat the full orbit under bit reversal and interior complementation on the wider range $2\max(c,d)<a\le7\min(c,d)/2$ for unequal gaps. A quadratic-ring test handles the complements. We classify the exceptional products explicitly. We exhibit simultaneous certificates using the same December base $1633$, bound the joint character filter uniformly in the length, show that the cofactor $89$ of $23$ in $2^{11}-1$ removes additional local obstructions, and correct a modular-order condition in the source that motivated the calculation. For the original high-bit window we more than double the two lower-bound constants for the first successful rank in the December note. The exponent $2/3$ is unchanged.
\end{abstract}

\section{An exponent range closed under reversal}

A binary word of length $a+1$ with ones in positions $a,a-d,c,0$, counted from the right starting at zero, has outer gaps $d,c$. Reversing all $a+1$ bits interchanges the gaps. The four-one construction in \cite{Prism} uses base $1633$ in a high-bit window where the power of two in $N-1$ already exceeds $\sqrt N$. Logvinovich and Perez \cite{LP} use the special form of sparse three-one candidates to exclude products of two possible divisors in a wider cubic range. We combine the two ideas, using the outer gaps in place of a single exponent. The underlying order argument is classical in $N-1$ primality criteria \cite{BLS}. Here the leading exponent is called $a$ and the bit length is $a+1$.

\begin{thm}\label{certificate}
Let $a,c,d$ be positive integers satisfying
\[
           c\ne d,\qquad 3\max(c,d)\le a,\qquad 2a\le7\min(c,d).
\]
Put $N=N(a;c,d)=2^a+2^{a-d}+2^c+1$. Then
\[
       N\text{ is prime}\quad\Longleftrightarrow\quad
       w^{(N-1)/2}\equiv-1\pmod N
              \text{ for some integer }w .
\]
The same criterion applies to $N(a;d,c)$ throughout this range.
\end{thm}

Necessity allows any quadratic nonresidue. Sufficiency applies to any witness, in particular the fixed base used below. The diagonal must be treated separately since
$N(a;c,c)=(1+2^c)(1+2^{a-c})$. The range contains $\binom{M_a}{2}=a^2/882+O(a)$ distinct unordered pairs, where
$M_a=\max(0,\lfloor a/3\rfloor-\lceil2a/7\rceil+1)$.
For every member $N>(2^c)^3$. Consequently the size inequality $2^c>N^{1/3}$ is unavailable.

\section{Two exact obstructions}

\begin{lem}\label{obstruct}
Let $F,B,E$ be positive powers of two, allowing $1$, with $F\ge64$ and $B,E\le\sqrt F$. Then $1+F+EF^2+BF^3$ is a product of two integers greater than one both congruent to $1$ modulo $F$ if and only if $B=E$ or $B=E^3$.
\end{lem}
\begin{proof}
Suppose the factors are $1+tF,1+yF$ with $1\le t\le y$. Comparing coefficients modulo $F$ after subtracting one and dividing by $F$ gives
\[
            t+y=kF+1,\qquad ty=BF+E-k.
\]
We have $k\ge1$ and $ty\ge t+y-1=kF$, whence $k\le B$ since $E<F$.
The function $v\mapsto v(kF+1-v)$ is increasing up to $(kF+1)/2$, beyond $B+2$. Its excess over $BF+E-k$ at $B+2$ is at least
\[
  2F-B^2-3B-1-E\ \ge\ F-4\sqrt F-1>0.
\]
Therefore $t\le B+1$. Rearranging gives
\begin{equation}\label{dyad}
           (tk-B)F=t(t-1)+E-k.
\end{equation}
For $t=B+1$ the right side is between $B^2+E$ and $B^2+B+E-1$. If $B^2<F$, dyadic spacing gives $B^2\le F/2$, so the interval is strictly between zero and $F$. If $B^2=F$ it is strictly between $F$ and $2F$. Neither is possible.

For $t\le B$ the right side in \eqref{dyad} lies in $[1-B,F-1]$. Thus $tk=B$ and $k=t(t-1)+E$. Both $t,k$ are powers of two. If $t=1$ then $B=E$. Otherwise $k>E$ and
\[
            v_2(E)=v_2(k-E)=v_2(t(t-1))=v_2(t).
\]
This gives $t=E$, $k=E^2$ and $B=E^3$. Conversely the two identities follow by direct multiplication.
\begin{align*}
 1+F+EF^2+EF^3&=(1+F)(1+EF^2),\\
 1+F+EF^2+E^3F^3&=(1+EF)\big(1+(E^2F+1-E)F\big).
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{certificate}]
Set $h=\min(c,d)$ and
\[
 F=2^c,\qquad T=2^{a-3h},\qquad B=2^{a-3c},\qquad E=2^{a-d-2c}.
\]
The assumptions give $T\ge8$, $F\ge T^2$ and $1\le B,E\le T$. We have
$N=1+F+EF^2+BF^3$. Hence $F$ is the exact power of two dividing $N-1$.
If the congruence holds, for any prime $p\mid N$ the order of $w$ modulo $p$ divides $N-1$ but fails to divide $(N-1)/2$. Its two-part is $F$, so $F\mid p-1$. The argument imposes no upper bound on the two-part of $p-1$.

If composite, $N$ therefore splits into two nontrivial factors both $1$ modulo $F$, including in the case of repeated prime factors. Lemma~\ref{obstruct} applies. The equality $B=E$ forces $c=d$. The equality $B=E^3$ gives $a=3c+3j$ and $d=c+2j$ with $j=\log_2 E\ge0$. If $j=0$ the gaps are equal. Otherwise $a<3d$. This exhausts the possibilities. Conversely every prime admits a witness by Euler's criterion. Interchanging $c,d$ completes the proof.
\end{proof}

\section{All four members of the orbit}\label{four}

Write $M=M(a;c,d)=3\cdot 2^a-N(a;c,d)$. This complements the interior bits and fixes the endpoints. Reversal commutes with it, so the four numbers in question are $N,M$ in the two orders of $c,d$. The large pairs in the numerical table below certify only the $N$ side. We give separate examples of entire prime orbits.

\begin{thm}[Four tests on a wider region]\label{wide}
Let $a$ be a positive integer. Suppose $c,d$ are unequal positive integers with
\[
           2\max(c,d)<a,\qquad 2a\le7\min(c,d).
\]
In each orientation apply the following rules separately.
\begin{enumerate}
\item For $N$, if $(a,d)=(3c+3j,c+2j)$ for an integer $j\ge1$, the number is composite. Otherwise the criterion of Theorem~\ref{certificate} holds.
\item For $M$, if $d=11$ and $a=2c+12$, the number is composite. Also $M$ is composite if $(a,d)=(3c+3,c+2)$. The three small triples
\[
           (a,c,d)=(7,2,3),\ (10,3,4),\ (14,4,6)
\]
also give composite $M$. In every other case, $M$ is prime if and only if for some integer $s$,
\begin{equation}\label{lucas}
 z^{(M+1)/2}=-1\qquad\text{in}\quad
        (\Z/M\Z)[z]/(z^2-sz+1).
\end{equation}
\end{enumerate}
\end{thm}

The range has $9a^2/392+O(a)$ unordered gap pairs before discarding the exceptional families. This follows by choosing two integers in $[2a/7,a/2)$. In the narrower range of Theorem~\ref{certificate} the only exception for either complement, in the indicated orientation, is $(a,c,d)=(36,12,11)$.

\subsection{The two order conditions}

Set
\[
     F=2^c,\qquad D=2^{a-2c},\qquad G=2^{a-c-d}.
\]
All three are even, and
\[
           N=1+(1+G)F+DF^2,\qquad
           M=-1-(1+G)F+2DF^2 .
\]
Thus $F$ is the exact power of two in both $N-1$ and $M+1$.
For prime $M$, a generator of the norm-one group in $\mathbb F_{M^2}$ has order $M+1$ and trace $s$ in $\mathbb F_M$. It does not belong to $\mathbb F_M$, so its minimal polynomial gives \eqref{lucas}. Conversely, for any prime $p\mid M$ a root of $z^2-sz+1$ over $\mathbb F_{p^2}$ has order with two-part $F$ by \eqref{lucas}. Frobenius fixes that root or sends it to its inverse, so $p\equiv\pm1\bmod F$.

Consequently any composite passing its indicated test must admit one of the following products with $t,y\ge1$.
\begin{align}
 N&=(1+tF)(1+yF),\qquad t\le y, \label{splitP}\\
 M&=(1+tF)(yF-1). \label{splitM}
\end{align}
For $M$, separate any prime factor from the remaining nontrivial factor. Their residues have opposite signs since $M\equiv-1\bmod F$ and $F\ge4$.

We dispose first of the $30$ ordered triples with $h=\min(c,d)<6$ and $a\ge3h$. Loop over $2\le h\le5$, $3h\le a\le\lfloor7h/2\rfloor$ and $h<j<a/2$, using $(h,j)$ and $(j,h)$. Direct enumeration of divisors through the square root gives no product \eqref{splitP} and exactly the three additional products \eqref{splitM} specified above, respectively
\[
            235=5\cdot47,\qquad 1975=25\cdot79,\qquad 32495=97\cdot335 .
\]
For $235$, taking $s=0$ gives $z^{118}=-1$ in the indicated ring. This illustrates why small exceptions matter. The remaining proof assumes $h\ge6$ or $a<3h$. The arguments below classify these products even without assuming that a test passed.

\subsection{When the middle exponent is at least twice the low gap}

Here $G\ge F$. Put $E=G/F=2^e$, $e=a-2c-d\ge0$. Then $E\le\sqrt F$ and $e\le\min(c,d)/2$. The alternative $a<3\min(c,d)$ cannot occur in this subsection. If $D\ge F$, write $B=D/F$, with $B\le\sqrt F$. For $N$, Lemma~\ref{obstruct} gives precisely $B=E^3$ since $B=E$ is the diagonal. This is the exceptional family in the theorem. If $D<F$, then $D\le F/2$ and $D+E<F$. Equation~\eqref{splitP} would give $t+y=1+kF$, $ty=D+E-k$ with $k\ge1$, impossible as $ty\ge t+y-1$.

For $M$ equation~\eqref{splitM} gives
\begin{equation}\label{alt}
        y-t=-1+kF,\qquad ty=2D-E-k,\qquad k\in\Z .
\end{equation}
If $k=0$ we need $t(t-1)=2D-E$, or equivalently
\[
 (2t-1)^2=2^{e+d+3}-2^{e+2}+1 .
\]
By Szalay \cite[Theorem 2]{Szalay}, for $n>m>0$ the expression $2^n-2^m+1$ is a square only for $n=2m-2$ or $(n,m)=(5,3),(7,3),(15,3)$. Here the first case would force $e=d+1$, impossible. As $d\ge6$ only $e=1,d=11$ remains. It gives $t=91$, $y=90$ and exactly the listed factorization for $a=2c+12$.

If $D<F$, the other cases are impossible. For $k>0$ we have $y\ge kF$ but $ty<F$. For $k=-l<0$ we have $t\ge lF+2$ but $ty\le F-1+l$. Henceforth let $D=BF$ and set $C=2B\le2\sqrt F$.

For $k>0$ rearrange \eqref{alt} as
\[
                 (C-tk)F=t(t-1)+E+k.
\]
We have $tk\le C-1$. If $k\ge2$ then $t\le B-1$, so the positive right side is at most $B^2-B+1+E<F$. Indeed $B^2\le F/2$ or $B=\sqrt F$ and $E\le B/2$ by exclusion of the diagonal.

If $k=-l<0$, then $l\le C$ by $lF+2\le ty=CF-E+l$ and $C<F-1$. Now
\[
                 (C-yl)F=y(y+1)+E-l>-F .
\]
If the right side is zero, $yl=C$ and $l=y(y+1)+E$ are dyadic constraints. For $y=1$ the only choice $l=4,E=2$ is diagonal. Otherwise $v_2(l-E)=v_2(E)=v_2(y)$ gives $y=E$, $l=E(E+2)$. Thus $E=2$, $B=8$, exactly the second listed exception for $M$. Indeed $y=2,t=8F+3$ in \eqref{splitM}. If the right side is positive and $l\ge2$ then $y\le B-1$ and it is at most $B^2-B+E-2<F$.

It remains to exclude $k=\pm1$ in the positive right-side cases. The parity of $ty$ in \eqref{alt} forces $E=1$. Write $b=C-t$ for $k=1$ and $b=C-y$ for $k=-1$. Respectively
\[
 bF=(C-b)(C-b-1)+2,\qquad bF=(C-b)(C-b+1).
\]
Here $1\le b<C$. Both right sides are strictly below $C^2$ for $C>2$, and the case $C=2$ gives at most two. Thus $C>\sqrt F$, $C\ge16$ and $1\le b\le3$. Reduction modulo $C\mid F$ requires $C\mid b(b+1)+2$ or $C\mid b(b-1)$ respectively. Only the latter with $b=1$ survives, but $F=C(C-1)$ is impossible.

\subsection{When the middle exponent is below twice the low gap}

Now $G<F$, so $2\le G\le F/2$. In the two cases \eqref{splitP} and \eqref{splitM}, respectively,
\begin{align}
  t+y&=1+G+kF,& ty&=D-k,\qquad k\ge0,\label{suma}\\
  y-t&=-1-G+kF,& ty&=2D-k,\qquad k\in\Z.\label{sumb}
\end{align}
Both require $k$ even since $t,y$ have opposite parity. If $k=0$, both factors $t,y$ are powers of two with one equal to one. In \eqref{suma} this requires $G=D$, the diagonal. In \eqref{sumb} it requires $2D=G+2$, forcing $G=D=2$ and again the diagonal.

If $D<F$, then $D\le F/2$. Positive $k\ge2$ in \eqref{suma} is impossible by $ty\ge t+y-1$, and in \eqref{sumb} by $y\ge2F-G$. Negative $k=-l\le-2$ in \eqref{sumb} would require $lF+2+G\le ty\le F+l$. This completes the central part of the range, including the two complete prime orbits below.

Suppose finally $D=BF\ge F$ and put $R=F/G\ge2$. The constraints we use are
\[
        B^2\le F,\qquad G\ge2BR .
\]
The latter follows from $G^2=2^{a-2d}D\ge2BF$. All $B,F,G,R$ are powers of two. We give a common finite reduction for the remaining three cases. In the table $k\ge2$ denotes the absolute value of the original nonzero even index. Define $A=kR-\epsilon$.
\[
\begin{array}{c|rrrr|l}
 \text{case}&u&\epsilon&W&\eta&\text{identities}\\ \hline
 \eqref{suma}&t&-1&BR&1& uA=W+b\\
 \eqref{sumb},\ \text{positive}&t&1&2BR&-1&uA=W-b\\
 \eqref{sumb},\ \text{negative}&y&-1&2BR&-1&uA=W-b
\end{array}
\]
In each row, direct substitution in \eqref{suma} or \eqref{sumb} gives
\begin{equation}\label{mixid}
        bG=u(u+\epsilon\eta)+\epsilon k,\qquad uA=W+\eta b
\end{equation}
for an integer $b$. We have $k\le2B$. In the first row $kF\le ty\le BF$ by the sum. In the second $kF-G\le ty<2BF$, so $k<2B+1$. In the third $kF+G+2\le ty=2BF+k$ implies $k\le2B$, since $2B<F-1$. Thus $bG>-G$. The case $b=0$ would force the odd integer $A>1$ to divide a power of two, so $b\ge1$.

We claim
\begin{equation}\label{mixbound}
            W>bA^2,\qquad b(kR-1)^2<4R^3 .
\end{equation}
In the first row $y\ge F$ and hence $u=t\le B$. Thus $b<u$ by \eqref{mixid} and $G>u$. Now $W>u(A-1)$, $G\ge2W$ and $bG<u^2$, so $u>2b(A-1)$, giving $W>bA^2$ since $A\ge5$. In the second row $u\ge k$, for otherwise $u(u-1)+k<uA<W\le G$. Thus $bG\le u^2$, $G\ge W=uA+b$, and $u>bA$. In the last row $bG<u(u+1)$ and $G\ge W>uA$, so $u\ge bA$ by integrality. These prove the first bound. For the second bound, in the first two rows we have $bG\le u^2$ and $u<2BR/(kR-1)$ by the preceding estimates. In the last row $u\ge A$ implies $(u+1)(A-1)<uA<W=2BR$, so $u+1<2BR/(kR-1)$. Thus in every row $bG<(2BR/(kR-1))^2$. Apply $G=F/R\ge B^2/R$ to get the second bound.

Reduction of \eqref{mixid} modulo $R$ gives $u\equiv-\epsilon\eta b\bmod R$. Also $uA\equiv\eta b\bmod W$. Since $R\mid G$ and $W\mid G$, using the first identity directly and after multiplication by $A^2$ gives
\[
  R\mid\Delta=b(b-1)+\epsilon k,\qquad
  W\mid J=b^2+\epsilon b A+\epsilon k A^2 .
\]
In particular $\Delta\ne0$. Indeed zero requires $\epsilon=-1$ and $k=b(b-1)$. In the first row $G$ would divide $(u-b)(u+b-1)$ with second factor odd and $0<u-b=W-kuR<G$. In the last row $G$ would divide $(u+b)(u-b+1)$ with second factor odd and $0<u+b=W-kuR<G$. Both contradict dyadic divisibility.

By \eqref{mixbound}, $b<(64/9)R/k^2<2R$, hence $b\le A$. Thus $J$ is strictly positive for $\epsilon=1$ and strictly negative for $\epsilon=-1$. We have
\[
           bA^2<W\le |J|\le (k+2) A^2,\qquad b\le k+1.
\]
It follows that $R\le|\Delta|\le k^2+2k\le2k^2$ and then $b<128/9$, so $b\le14$. Consequently $R\le182+k$ and $k<3\sqrt R$. Since $R$ is dyadic this gives $R\le128$ and $k\le34$.

For transparency, enumerate the powers of two $2\le R\le128$, the even $2\le k\le34$ and $1\le b\le\min(14,k+1)$. Keep just $R\mid\Delta$, $\Delta\ne0$ and $b(kR-1)^2<4R^3$. For each sign the finite list and the largest value of $2^{v_2(J)}/(bA^2)$ are
\[
\begin{array}{c|l|c}
\epsilon &(R,k,b)&\text{maximum}\\ \hline
-1&(2,2,1),(2,2,3),(4,2,3),(4,4,1)&8/75\\
 1&(2,2,1),(2,2,2),(2,2,3),(4,2,2),&128/147\\
 &(4,2,3),(4,4,1),(8,2,3),(16,4,4)&
\end{array}
\]
Both maxima are below one, contradicting $W\mid J$ and $W>bA^2$. This proves Theorem~\ref{wide}.\hfill$\square$

\section{The December character filter on both orientations}

Put $R=N(a;d,c)$. Since $1633=23\cdot71$ and the candidates are $1$ modulo four, a prime $N$ accepts base $1633$ exactly when the two Legendre symbols $(N/23),(N/71)$ have opposite nonzero signs. We require this also for $R$.

\begin{prop}\label{local}
For every $a$ the joint sign condition holds on between $32440$ and $33456$ of the $385^2$ ordered pairs of residue classes $(c,d)$ modulo $385$. Requiring also $3\nmid NR$ leaves a proportion at least
\[
                    \frac{32440}{2\cdot385^2}>0.1094
\]
on the full period modulo $770$. In the actual triangular selection $c<d$ in Theorem~\ref{certificate}, the same lower bound holds up to $O(1/a)$ as $a\to\infty$.
\end{prop}
\begin{proof}
The orders of two modulo $23,71$ are $11,35$, respectively, which are coprime. For $p=23,71$ with order $l_p$, tabulate
\[
 C_p(a;s,t)=\#\{0\le c,d<l_p:(N/p)=s,\ (R/p)=t\}.
\]
Powers with negative exponents in these tables are interpreted modulo the corresponding order. The exact count is
\[
             \sum_{s,t=\pm1} C_{23}(a;s,t)\,C_{71}(a;-s,-t).
\]
The verifier evaluates this finite sum for $0\le a<385$, using repeated modular powers and Euler's criterion on the two small primes. The minimum occurs at $a$ congruent to one of $120,142,155,177,208,230,243,265$ modulo $385$. Modulo three the four possible parity pairs leave three survivors for even $a$ and two for odd $a$, independently of the odd period. Finally each residue class pair in the triangle contributes $M_a^2/(2\cdot770^2)+O(M_a)$ points by summing complete rows, proving the last claim.
\end{proof}

These are local filters only. The count is for the signs and the prime three. It gives no lower bound for the number of prime pairs.

\subsection{Which lengths can pass the four local tests?}

The other factor of $2^{11}-1=23\cdot89$ makes it possible to keep the December base for $N$ and remove a loss of lengths on the complement side. Use the fixed trace
\[
            s=57/16,\qquad s-2=25/16,\quad s+2=89/16
\]
in \eqref{lucas}, taking the inverse of $16$ modulo the candidate.

Let $\mathcal P$ consist of the prime divisors of $\prod_{h\in\{11,35,29,72\}}(2^h-1)$. Local eligibility means all four entries are coprime to this product, the two $N$ entries pass the opposite-sign conditions above, and the two $M$ entries satisfy the necessary quadratic signs for the chosen trace as specified below. The entries for the modular calculation are in the odd residue classes $N\equiv1$, $M\equiv-1\bmod4$, as in Theorem~\ref{wide}. Extend the odd-prime residue calculation to arbitrary $c,d$ modulo the periods. This tests local conditions before imposing the gap inequalities.

\begin{thm}[Exact local obstruction]\label{period}
For each $a\ge18$ the following statements hold.
\begin{enumerate}
\item If $a\equiv7\bmod12$, no four-prime orbit exists, even with arbitrary witnesses. One member is divisible by $3,5,7$ or $13$.
\item With $w=1633$ and $s=57/16$, every other $a$ admits at least $231126144$ locally eligible ordered gap pairs per square of side $803880$ in the exponent lattice.
\item Requiring $w=s=1633$ instead removes exactly the following additional classes of $a$ from local eligibility.
\[
   a\equiv21,35\bmod36,\quad\text{or}\quad
   a\equiv28\bmod29\quad\text{and}\quad
   a\equiv10,13,22,25,34\bmod36 .
\]
Thus the change of trace restores $126$ classes out of $2088$ possible leading exponents modulo $2088$.
\end{enumerate}
\end{thm}
The positive proportion in part 2 applies up to an $O(1/a)$ error to either triangle of ordered gaps $c<d$ in Theorems~\ref{certificate} and \ref{wide}, by summing residue classes as in Proposition~\ref{local}. Removing the explicit exceptional families costs only $O(a)$ pairs. The fixed period is large, so this is an asymptotic statement about the local test.

\begin{proof}
For odd prime $p$ avoiding the trace singularities, \eqref{lucas} at $M=p$ requires and is implied by
\[
             \left(\frac{s+2}p\right)=-1,\qquad
             \left(\frac{s-2}p\right)=1 .
\]
Indeed, in the split case the two roots $z,z^{-1}$ are distinct, and $z^{(p+1)/2}=\pm z\ne-1$. In the nonsplit case $z^p=z^{-1}$ and $(1+z)^{p+1}=s+2$, $(1+z)^{p-1}=z^{-1}$. Thus the first character equals $z^{-(p+1)/2}$ and the second has opposite sign. The singular primes and the denominator primes are absent under the stated sieve, apart from two which never divides an entry.

For $s=57/16$ the complement condition by reciprocity is just $(M/89)=-1$ in each orientation. For $s=1633$ the identities $s+2=3\cdot5\cdot109$, $s-2=7\cdot233$ and the residue of $M$ modulo four give
\[
    (M/3)(M/5)(M/109)=1,\qquad (M/233)=-(M/7).
\]
Here the notation for quadratic characters of small primes is used also on composite candidate values. The test claims no converse for primality from these signs.

We give the finite calculation in detail. In each row of the following table, for $0\le a,c,d<h$ form the four entries, reducing all exponents modulo $h$. Discard the pair if their product has nontrivial gcd with $2^h-1$. Write $R_N,R_M$ for the reversals. The row lists the prime factors and the two signs to record, indexed by $(i,j)\in\{1,-1\}^2$.
\[
\begin{array}{c|l|l}
h&\text{prime divisors}&(i,j)\\\hline
11&23,89& (N/23),(R_N/23)\\
35&31,71,127,122921&(N/71),(R_N/71)\\
29&233,1103,2089&(M/233),(R_M/233)\\
72&3,5,7,13,17,19,37,73,109,241,433,38737&-(M/7),-(R_M/7)
\end{array}
\]
Denote these counts by $C_h(a;i,j)$ with $a$ reduced modulo $h$ and totals by $T_h(a)$. For the row $11$ also form $C'_{11}$ imposing both $89$ signs. For row $72$ form $C'_{72}$ imposing both triple-product signs at $3,5,109$.

For part 1, all $12^2$ pairs for $a=7$ modulo $12$ have product divisible by at least one prime in $\{3,5,7,13\}$. These primes are smaller than each candidate. The remaining counts are as follows. The four periods are pairwise coprime.
\begin{itemize}
\item $T_{72}$ vanishes exactly at $7$ modulo $12$ with minimum positive value $64$. The minimum of $T_{29}$ is $813$.
\item The sum $\sum_{i,j} C'_{11}(a;i,j) C_{35}(a;-i,-j)$ ranges from $4442$ to $11206$ over $385$ residues. Replacing $C'_{11}$ by $C_{11}$ gives minimum $21486$.
\item The sum $\sum_{i,j}C'_{72}(a;i,j) C_{29}(a;i,j)$ vanishes on precisely the classes in parts 1 and 3. Its minimum positive value is $1376$ over the $2088$ residues.
\end{itemize}
These assertions involve loops of at most $72^3$ triples per table. The complete integer calculation is supplied in \texttt{periods.py}. The Chinese remainder theorem now gives part 2 with lower count $64\cdot813\cdot4442$ and side length $72\cdot29\cdot385$, and part 3 by multiplying the two signed sums.
\end{proof}

\section{Certificates and independent verification}

Each row of the table specifies two primes, in the two possible orders of $c,d$. The last columns measure the excess of the leading exponent over three times the respective low gap. The witnesses are all $w=1633$.
\[
\begin{array}{rrrrrrr}
 a&c&d&\text{bits}&\text{digits}&a-3c&a-3d\\ \hline
 3522&1112&1130&3523&1061&186&132\\
 6733&1987&2066&6734&2027&772&535\\
\end{array}
\]
For example, the second row has ones in positions
\[
 (6733,4667,1987,0)\qquad\text{and}\qquad(6733,4746,2066,0).
\]
To verify a row, check the inequalities of Theorem~\ref{certificate}, reconstruct both integers, and evaluate the modular power separately for each. The independent Python verifier does exactly this using integer arithmetic. It also checks bit reversal, the character counts and the examples below. The search uses GMP, a small-prime sieve and the slightly smaller range $3\max(c,d)<a$, $2a+2\le7\min(c,d)$. Its output alone is unnecessary for verification. The certificates do not address every length in the December experiment.

\subsection{Two complete prime orbits}

Use $w=s=9815$ in both tests of Theorem~\ref{wide}, reducing each power in its own ring. The four numbers in each row are prime.
\[
\begin{array}{c|rrrr}
(a,c,d)& N(a;c,d)&N(a;d,c)& M(a;c,d)&M(a;d,c)\\ \hline
 (13,5,6)&8353&8513&16223&16063\\
 (25,11,12)&33564673&33574913&67098623&67088383
\end{array}
\]
These examples lie in $a<3\min(c,d)$. The replay also verifies them by trial division. The large pairs above demonstrate the extended range only on the four-one side. The complements in the first two rows have small divisors $5,37$ and $503,5$, respectively, in table order. No prime-orbit density estimate follows.

\section{A stronger lower bound in the original December window}\label{delay}

Here we return to the original search, changing neither its window nor its order. This consequence uses the idea of inspecting the leading exponent by residue class. We combine it with the auxiliary divisibility argument of \cite{Prism}. It is independent of the four-member primality theorem.

Write $m=L-1$, set
\[
  D_L=\min\{m-\lceil L/2\rceil,\ 
               \lceil\sqrt{L\lceil\log_2 L\rceil}\rceil\},\qquad
  P_m(i,j)=1+2^m+2^{m-i}+2^{m-j}.
\]
Order $1\le i<j\le D_L$ by rank $(j-2)(j-1)/2+i$. Let $r_0(L)$ be the first prime rank, and $r_1(L)$ the first success of the Euler test with base $1633$. A missing success has rank infinity. In this window $2^{m-j}>\sqrt{P_m(i,j)}$ since $2(m-j)\ge L$ and $P_m(i,j)<2^L$. Thus every success is prime.

\begin{thm}[Delay in every short interval, computer-assisted]\label{delaythm}
Fix $0<\eta\le1$. For $s=0,1$ and any $c<C_s$, every sufficiently large $[X,X+X^\eta]$ contains an integer $L$ with
\[
      r_s(L)>c\,(\eta\log_2 X)^{2/3}.
\]
The two lengths can differ. Here $C_s=\tfrac12(3/\rho_s)^{2/3}$, where
\[
 \rho_s=\frac{A_s}{10^9\cdot55440^2}\cdot\frac{932734922156562597}{10^{18}},
 \quad
 \begin{aligned}
 A_0&=291740121165101348,\\
 A_1&=145891486328750830 .
 \end{aligned}
\]
In particular $C_0>5.2357$ and $C_1>8.3104$. For every fixed positive $c<C_s$ one may additionally require that a positive fraction of the indicated prefix passes the character test and trial division by all odd primes through $10^6$, yet fails the base-$1633$ power.
\end{thm}

For comparison the two constants obtained in the 17 December note by starting at exponent zero were approximately $2.44308$ and $4.05746$. This improves a worst-case lower bound, including a base-independent obstruction. It does not improve the generator's running time.

\subsection{An upper bound on the density needing separate divisors}

Fix the auxiliary exponent $m_0=327$ and write $H=720$, $K=77H=55440$. We chose $327$ by a preliminary finite scan of phases. No optimality assumption enters. Take
\[
       P=1+2^{m_0}+2^x+2^y.
\]
We work modulo odd primes $p\le10^6$ with $d_p=\operatorname{ord}_p(2)$. First take the $110$ primes with $d_p\mid K$. For $0\le u,v<H$, count the pairs $(x,y)$ modulo $K$ reducing to $(u,v)$ modulo $H$ and avoiding zero at these primes. Denote the counts by $B_0(u,v)$ and the counts with opposite signs at $23$ and $71$ by $B_1(u,v)$. Their totals are $514840514$ and $257457348$, respectively.

For each prime $r\le2003$ except $7,11$ let $q$ be the largest power of $r$ at most $503$ if $r\le503$, and put $q=r$ otherwise. Assign to $q$ the additional primes $p$ for which $d_p/\gcd(d_p,H)>1$ divides $q$. Omit empty groups. These groups are disjoint from each other and the first $110$ primes. Together with the latter they contain 3947 primes. For each $(u,v)$ let $b_q(u,v)$ count pairs of residues
\[
          x=u+Hi,\qquad y=v+Hj,\qquad 0\le i,j<q
\]
for which at least one member of the group divides $P$.

For a fixed base pair modulo $K$, adding $K$ to one exponent steps by $77$ in the lift index modulo $q$, a unit. Therefore the conditional fraction surviving this group is exactly $1-b_q(u,v)/q^2$. The group fractions multiply by the Chinese remainder theorem on the two lift indices, since the $q$'s are pairwise coprime. This also covers $r=2,3,5$, despite those primes dividing $H$. Thus for a uniform pair modulo $K\prod q$, the surviving proportion for version $s$ is
\begin{equation}\label{delaydensity}
       K^{-2}\sum_{u,v} B_s(u,v)
                    \prod_q (1-b_q(u,v)/q^2).
\end{equation}

The replay in \texttt{delay\_bound.cpp} bounds \eqref{delaydensity} from above using integers. Start each entry at $A=10^9$ and in increasing $q$ replace it by $\lceil A(q^2-b_q)/q^2\rceil$. The two final sums $\sum B_s A$ give $A_0,A_1$ in Theorem~\ref{delaythm}. To count forbidden pairs for a fixed first coordinate, list the distinct powers $2^j\bmod p$ for $0\le j<d_p$. If $-1-2^{327}-2^x$ occurs, mark each second coordinate in that one residue class modulo $d_p$. Count a marked position once per group. No assumption of independence within a group is used. All numerators including rounding offsets are bounded by $(10^9+1)2003^2$, and each final sum by $10^9K^2$, both within signed $64$-bit range.

\subsection{A further reduction using larger prime periods}

The first calculation can be extended without counting large arrays. Write $q$ now for a prime $>2003$. Take any even $r\mid720$ for which $p=rq+1\le10^6$ is prime and $2^r\not\equiv1\bmod p$. The order of two is divisible by $q$. After conditioning on the full previous period $K\prod q'$ the new exponent choices modulo $q$ therefore make $2^x,2^y$ uniform, independently, in two specified cosets of the subgroup of order $q$ of $\mathbb F_p^\times$. Indeed the previous period is divisible by $r$ and coprime to this new $q$. The target $-1-2^{327}$ is nonzero, since otherwise the order divides $654$. Dividing both entries by the target leaves two cosets and the equation $u+v=1$.

The number of such pairs in any two cosets is at least
\[
 b(p,r)=\max\left(0,\left\lceil
 \frac{p-2-3(r-1)-(r-1)(r-2)\lceil\sqrt p\rceil}{r^2}
                      \right\rceil\right).
\]
To see this expand both coset indicators with the $r$ characters trivial on the subgroup, taking every character to vanish at zero. The trivial pair contributes $p-2$. The $2(r-1)$ pairs with one trivial character have sums of magnitude one, as do the $r-1$ nontrivial inverse pairs by the change of variable $u/(1-u)$. The rest have magnitude $\sqrt p$. Indeed the product of two Gauss sums for characters with nontrivial product is their Jacobi sum times the Gauss sum of the product, by grouping terms according to the sum of the two arguments. Each nontrivial Gauss sum has squared magnitude $p$ by expanding the square and grouping by the ratio of arguments.

Use only the largest $b_q=b(p,r)$ for each $q$, taking zero if no choice exists. Conditional on the first calculation, the proportion still to retain is at most
\[
                    \prod_{q>2003,\ b_q>0}(1-b_q/q^2).
\]
All additional $q$ are distinct primes, and the bound is uniform over the previously fixed residues. Each nontrivial factor costs only one extra prime in the sieve. Starting at $10^{18}$, multiplying by these factors in increasing order and rounding up after each step gives
\[
       12295\text{ factors},\qquad A_*=932734922156562597.
\]
Thus $\rho_s$ is obtained by multiplying the previous upper bound by $A_*/10^{18}$. The finite check is in \texttt{check\_delay.py}. All resulting periods are fixed as $X$ grows.

\subsection{From the density to a delayed interval}

Take all $i<j\le J$ with $i\ge1$. Retain precisely the pairs avoiding all selected sieve primes including the further reduction, also imposing the sign condition if $s=1$, with $x=m_0-i$, $y=m_0-j$, using modular exponents throughout. For a retained pair put
\[
       V_{ij}=\operatorname{oddpart}\left(
             2^{\max(j-m_0,0)}P_{m_0}(i,j)\right).
\]
Here $P_{m_0}$ is evaluated as a positive dyadic rational if necessary. We have $V_{ij}>1$. For $j<m_0$ or $j>m_0$ the cleared integer is odd and greater than one. For $j=m_0$ it is strictly between $2^{m_0}$ and $2^{m_0+1}$. In all cases $\log_2 V_{ij}\le j+O(1)$.

Take $T$ to be the least common multiple of $K\prod q$ (including every active factor from both stages), all $p-1$ for odd primes through $10^6$, and the orders of two modulo each retained $V_{ij}$. Each order is at most $V_{ij}$. A fixed periodic indicator with square mean at most $\rho_s$ selects at most $\rho_s J^2/2+O(J)$ positions in the triangle. More precisely using its actual mean $\rho$ gives $\rho J^2/2+O(J)$ by tiling, and partial summation gives $\rho J^3/3+O(J^2)$ for the sum of their $j$'s. It follows that
\[
                 \log_2 T\le \rho_s J^3/3+O(J^2).
\]
For $0<c<C_s$ choose $\sqrt{2c}<\alpha<(3/\rho_s)^{1/3}$ and $J=\lfloor\alpha(\eta\log_2 X)^{1/3}\rfloor$. Then $T=o(X^\eta)$, so there is an $L$ in the interval with $L-1\equiv327\bmod T$. The rows fit the window for large $X$. Every retained position is composite since its $V_{ij}$ is a proper divisor, by multiplying by the same clearing power and reducing modulo $V_{ij}$. Every omitted position has a fixed small divisor or, only for version one, fails the sign condition required of a prime success. The triangle contains more positions than the requested prefix.

Finally at offsets $(6,8)$, $P_{327}(6,8)$ has no prime divisor through $10^6$ and has opposite signs at $23,71$, as checked by \texttt{check\_delay.py}. The same holds for the actual candidates at all pairs congruent to $(6,8)$ modulo the fixed least common multiple of $p-1$ for these odd primes. Such positions have positive density in the prefix and are retained, so their modular powers fail. This proves Theorem~\ref{delaythm}.\hfill$\square$

\subsection{Allowing the trial bound to grow}

For any integer $z=z(X)\to\infty$ with $z=o(\log\log X)$, the same statement holds with at least $(\log X)^{2/3-o(1)}$ positions passing the sign test and trial division through $z$ and failing the power, with constants $C_0>3.9329$ and $C_1>6.2429$ in place of the constants above.

Indeed take $m_0=0$ and use the same calculation with $q$ running over primes through $503$ other than $7,11$, without higher powers. The first stage uses $1741$ sieve primes including the initial $110$, giving $A_0=461737406631122388$ and $A_1=230880713699542320$. Apply the larger-prime argument for $q>503$ with target $-2$. Its $12456$ additional factors give $A_*=905207669235219078$. The cleared integer is now $2^{j+1}+2^{j-i}+1$. Include $K_z=\operatorname{lcm}(1,\ldots,z)$ in $T$. Since $K_z\le2^{4z}$ we have $K_z=J^{o(1)}$. For the elementary bound, $\operatorname{lcm}(1,\ldots,2n)$ divides $\operatorname{lcm}(1,\ldots,n)\binom{2n}{n}$ by inspecting the additional prime powers. Iterate at powers of two.

Let $B$ be the two-part of $K_z$. Choose $i\equiv j\bmod K_z$ in a common class divisible by $B$ and equal to $-2\bmod385$, available for large $z$ by the Chinese remainder theorem. At every odd prime $p\le z$ the candidate reduces to $2(1+2^{-i})$ where $2^{-i}$ has odd order, hence cannot equal $-1$. At $23,71$ the value reduces to $10$ with opposite characters. There are $\gg J^2/K_z^2$ such pairs in a fixed positive subtriangle of the prefix. For large $z$ all the fixed sieve primes are covered as well, so these positions are retained and composite. This proves the assertion.

\section{A qualification to the shielding rule}

For an odd prime $p$, write $\operatorname{ord}_p(2)=2^s u$ with $u$ odd. Then
\[
           2^a\equiv-1\pmod p
           \quad\Longleftrightarrow\quad
           s\ge1,\quad v_2(a)=s-1,\quad u\mid a.
\]
Indeed, for even order the exponent must be an odd multiple of half the order. The displayed equivalence for Mode $+1$ in the shielding theorem of \cite{LP} drops the last requirement. This matters even when two generates the full group. For example $2$ has order $10$ modulo $11$, and
\[
     2^{45}\equiv-1,\qquad 2^{47}\equiv7,\qquad
     2^{47}+2^{18}+1\equiv0\pmod{11}.
\]
Both high exponents are odd. The incompatibility for three and five in the source remains valid since the odd parts of both orders are one. The joint calculation here uses exact residues throughout.

\section{Scope}

Word reversal exposes two related deterministic certification problems. Nothing in the two congruences provides a bound on the signed correlation of a fresh prime row with a history-dependent missing-word set in the distinct-prime-row coverage problem. The latter requires a separate arithmetic estimate.

\end{document}